\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\tr}{tr}

\allowdisplaybreaks[2]
\author{Eren Ercan}
\thanks{\textit{Email address:} \texttt{eren321@gmail.com}}
\date{}
\title[Biased stochastic gradients on quadratics]{Two-eigenvalue convergence rates and finite-horizon bounds for biased stochastic gradients}
\hypersetup{pdftitle={Two-eigenvalue convergence rates and finite-horizon bounds for biased stochastic gradients},pdfauthor={Eren Ercan}}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
For stationary linear iterations on quadratics with separate relative bounds on conditional bias and variance, two eigenvalues attain the worst mean-square rate. For gradient descent they may be chosen as the spectral endpoints, although testing each endpoint separately can underestimate the rate. We also determine the worst transient growth under arbitrary time-dependent coefficients and mixed absolute and relative error budgets. At horizon $T$, at most $2T+1$ eigenvalues suffice and a Gram recursion realizes the optimum on every sample path. An explicit discretization bound gives certified spectral approximations.
\end{abstract}
\maketitle

\section{A mixed relative error model}

An inexact oracle may spend its bias along one eigenspace and its variance along another. Separate worst-case bounds on each scalar mode can miss this possibility. We study a class containing gradient descent, heavy ball and fixed extrapolation methods on positive definite quadratics. Deterministic relative errors have been studied by frequency-domain arguments \cite{G}. The quadratic certificates below belong to the framework of integral quadratic constraints \cite{LRP}. The issue here is their necessity for a mixed oracle and the dimension needed to attain a worst case.

Fix a compact nonempty set $\Lambda\subset(0,\infty)$ and continuous matrices $A_\lambda\in\R^{p\times p}$, $B_\lambda\in\R^{p\times1}$, $C_\lambda\in\R^{1\times p}$ on it. Choose any finite spectrum in $\Lambda$ with multiplicities $m_\lambda$. Suppress time subscripts and write $X_\lambda\in\R^{p\times m_\lambda}$ for the state in one eigenspace. One update is
\begin{equation}\label{eq:step}
 Y_\lambda=C_\lambda X_\lambda,\qquad
 X_\lambda^+=A_\lambda X_\lambda+B_\lambda(D_\lambda+N_\lambda).
\end{equation}
Rows $D_\lambda$ are predictable. Given the past, including the current state, the concatenated noise row $N$ is centered. The only bounds are
\begin{equation}\label{eq:budgets}
 \|D\|^2\le\delta^2\|Y\|^2,\qquad
 \E(\|N\|^2\mid\text{past})\le\sigma^2\|Y\|^2
\end{equation}
for fixed $\delta,\sigma\ge0$. Norms are Euclidean, or Frobenius on states, summed in squares over modes. For heavy ball with step $\eta$ and momentum $\beta$, for example,
\[
 A_\lambda=\begin{pmatrix}1+\beta-\eta\lambda&-\beta\\1&0\end{pmatrix},
 \quad B_\lambda=(-\eta,0)^t,\quad C_\lambda=(\lambda,0).
\]
The state holds current and previous errors in position. We allow arbitrary initial states. The squared rate is
\[
 R=\limsup_{t\to\infty}
 \left(\sup\frac{\E\|X_t\|^2}{\|X_0\|^2}\right)^{1/t},
\]
where each supremum covers all allowed finite spectra, oracles and deterministic nonzero starting states.

\section{The rate test}

For one mode use a positive semidefinite matrix and a scalar
\[
 M=\begin{pmatrix}P&T\\ T^t&d\end{pmatrix}\succeq0,\qquad n\ge0,
 \qquad P\in\R^{p\times p}.
\]
Define, suppressing the subscript $\lambda$,
\[
 Q=[A\ B]M[A\ B]^t+nBB^t,\qquad
 y=CPC^t,\qquad v=(d-\delta^2 y,n-\sigma^2 y).
\]
All these maps are linear for fixed $\lambda$.

\begin{theorem}\label{th:rate}
$R$ equals the largest $r\ge0$ for which one can choose at most two modes and data $M_\lambda,n_\lambda$ as above satisfying
\begin{equation}\label{eq:witness}
 Q_\lambda\succeq rP_\lambda,\qquad
 \sum_\lambda v_\lambda\le0,\qquad \sum_\lambda\tr P_\lambda=1.
\end{equation}
The middle inequality is componentwise. For each such witness there is an oracle with at most $p+2$ copies per mode and $\|X_t\|^2\ge r^t\|X_0\|^2$ on every sample path.

Equivalently $r>R$ precisely when there exist $a,b\ge0$, a number $\epsilon>0$ and uniformly bounded $H_\lambda\succ0$ such that for every mode and all $M\succeq0,n\ge0$,
\begin{equation}\label{eq:cert}
 \tr H_\lambda(Q-rP)
 \le (a,b)\cdot v-\epsilon(\tr M+n).
\end{equation}
The $H_\lambda$ may be taken from a finite list with a common positive lower bound.
\end{theorem}

At fixed $r$ and fixed modes the witness test is semidefinite feasibility. To check \eqref{eq:cert}, write $J=[I_p\ 0]$ and $e$ for the final coordinate vector. With $s=a\delta^2+b\sigma^2$ the two strict tests before imposing a uniform margin are
\begin{align*}
 [A\ B]^tH[A\ B]-rJ^tHJ+sJ^tC^tCJ-aee^t&\prec0,\\
 B^tHB&< b.
\end{align*}
Both multipliers must work across the whole spectrum.

\begin{proof}
For a state and a predictable bias take $M$ to be the row Gram matrix of $(X;D)$ and set $n=\E(\|N\|^2\mid\text{past})$ in each mode. Then $Q$ is the conditional expectation of the new row Gram matrix. Summing \eqref{eq:cert} and applying \eqref{eq:budgets} gives contraction of $\sum_\lambda\tr H_\lambda X_\lambda X_\lambda^t$ in conditional expectation by at most $r-\epsilon/\sup_\lambda\|H_\lambda\|$. A uniform positive lower bound follows if necessary by decreasing the margin and adding a sufficiently small common multiple of the identity, by compactness. This proves $R<r$.

Next suppose \eqref{eq:witness} holds. Use $p+2$ copies of each mode. Start with row Gram matrices $P_\lambda$. At a step where $X_\lambda X_\lambda^t\succeq r^t P_\lambda$, prescribe the augmented row Gram matrix
\[
 \begin{pmatrix}
 X_\lambda X_\lambda^t&r^t T_\lambda\\
 r^t T_\lambda^t&r^t d_\lambda
 \end{pmatrix}.
\]
It is positive semidefinite, and a realizing last row can be chosen while keeping the previous rows, by orthogonal equivalence of Gram representations. Take $N_\lambda$ in a direction perpendicular to all these rows, of length $\sqrt{r^t n_\lambda}$, with a fresh fair sign. These choices can be made predictably before sampling the sign, for instance by Gram--Schmidt with the coordinate order fixed. The budgets hold pathwise for the squared lengths by the trace inequalities for $P_\lambda$. Orthogonality gives
\[
 X_\lambda^+(X_\lambda^+)^t
 =r^tQ_\lambda+A_\lambda(X_\lambda X_\lambda^t-r^tP_\lambda)A_\lambda^t
 \succeq r^{t+1}P_\lambda.
\]
This proves the lower bound. When $r=0$ only the initial step matters.

It remains to establish the alternative. For each mode take the compact convex base $\mathcal B=\{M\succeq0,\ n\ge0,\ \tr M+n=1\}$. Form the union $K\subset\R^2$ of its images $v$ restricted to $Q-rP\succeq0$ as $\lambda$ varies. This set is compact by continuity. If its convex hull meets the closed negative quadrant, the intersection contains a point on the boundary of the hull, by moving in direction $(-1,-1)$ until exit. A point on a supporting line of a planar compact convex hull is a convex combination of at most two generators. Absorb the coefficients into their data. The total trace of $P$ is positive, since otherwise $v\le0$ in the aggregate forces all $d,n$ to vanish. Normalize the trace to obtain \eqref{eq:witness}. Repeated modes may be combined.

Otherwise strict separation gives $a,b\ge0$ with $(a,b)\cdot v>0$ on $K$. If $K$ is empty take $a=b=0$. For each fixed mode, the convex compact set
\[
 \{(Q-rP,(a,b)\cdot v):(M,n)\in\mathcal B\}
\]
is disjoint from the cone of pairs $(F,u)$ with $F\succeq0$, $u\le0$. Strict separation gives $H\succeq0$ and $c\ge0$ with $c(a,b)\cdot v-\tr H(Q-rP)>0$ on the base. By compactness we may perturb $c,H$ to be strictly positive and rescale to $c=1$. The inequality persists on a neighborhood of the mode with a positive margin. A finite subcover gives \eqref{eq:cert}. Finally $R$ is finite by bounded coefficients and the two budgets. The alternative at $r=R$ gives attainment.
\end{proof}

\section{Gradient descent without a matrix program}

In gradient coordinates take $A=1-\eta\lambda$, $B=-\eta\lambda$, $C=1$, $\eta>0$. We give the test for a finite list of eigenvalues. Put $u=|1-\eta\lambda|$, $w=\eta\lambda$. For a proposed $r>\max_\lambda u^2$ and $0\le t\le1$ define
\[
 m_\lambda(t)=\min_{0\le x\le(\sqrt r-u)/w}
       \left\{t x^2+(1-t)\frac{r-(u+w x)^2}{w^2}\right\}.
\]

\begin{corollary}\label{cor:scalar}
$R<r$ if and only if
\[
 \max_{0\le t\le1}\left(\min_\lambda m_\lambda(t)
       -t\delta^2-(1-t)\sigma^2\right)>0.
\]
The maximization is concave. The inner minimizer is the right endpoint for $t\le1/2$ and otherwise the smaller of the right endpoint and $(1-t)u/((2t-1)w)$.
\end{corollary}
\begin{proof}
With $P>0$ normalize by $P$ and take $x=\sqrt{d/P}$. The largest $Q/P$ permitted by the cross term is $(u+wx)^2+w^2 n/P$, attained by a signed collinear bias. Thus the minimum cost of the two budgets at prices $t,1-t$ is $m_\lambda(t)$. A mode with $P=0$ only spends budget and can be removed. The closed convex hull of the normalized cost curves plus the nonnegative quadrant contains $(\delta^2,\sigma^2)$ precisely when a finite mixture works. Each point above a curve permits its indicated budgets as upper bounds. The planar argument in the theorem reduces a feasible mixture to two modes. Separation gives the stated test, and minimizing the displayed quadratic gives the formula.
\end{proof}

\begin{example}\label{ex:two}
Take $\eta=1$, $\Lambda=\{1/10,1\}$, $\delta=9/10$, $\sigma=2/5$. On a single mode the worst squared rate is $(u+w\delta)^2+w^2\sigma^2$. The maximum of these two rates is $0.9817$. Assign $P=0.85$ to the first mode and $P=0.15$ to the second. Spend the entire squared bias budget $0.81$ on the first and variance $0.16$ on the second. The two growth factors are
\[
 (0.9+0.09/\sqrt{0.85})^2>0.995,\qquad 0.16/0.15>1.
\]
This gives a single persistent oracle beating the best one-mode rate.
\end{example}

\section{Several noise budgets}

In a distributed implementation separate sources of noise may be controlled by different measurements of the state. Replace the stochastic part of \eqref{eq:step} by $\sum_{i=1}^s B_{\lambda i}N_{\lambda i}$ where the $B_{\lambda i}$ are continuous columns. Let the concatenated rows for distinct $i$ have zero conditional cross covariance, zero conditional means and bounds
\[
 \E(\|N_i\|^2\mid\text{past})\le
  \sigma_i^2\sum_\lambda\|C_{\lambda i}X_\lambda\|^2
\]
for continuous rows $C_{\lambda i}$. Keep the original bias budget.

\begin{corollary}\label{cor:several}
In this model the worst squared rate is attained using at most $s+1$ eigenvalues with at most $p+1+s$ copies each. In \eqref{eq:witness} use
\begin{align*}
 Q&=[A\ B]M[A\ B]^t+\sum_i n_i B_i B_i^t,\\
 v&=(d-\delta^2y,\ (n_i-\sigma_i^2 C_iPC_i^t)_{i=1}^s),
 \qquad n_i\ge0.
\end{align*}
\end{corollary}
\begin{proof}
In the separating argument normalize by $\tr M+\sum_i n_i=1$. The cost space has dimension $s+1$, and its supporting face has affine dimension at most $s$. Carath\'eodory's theorem gives $s+1$ generators. The separation in the space of matrices and one scalar is unchanged. For realization in one mode choose $s$ orthonormal rows perpendicular to the state and bias. Put each noise row along its own direction, scaled by $\sqrt{r^t n_i}$ and given its own independent fair sign. All cross terms then vanish pathwise, and the same domination induction applies.
\end{proof}

\section{Endpoint reduction and transient growth}

\begin{theorem}\label{endpoints}
For gradient descent on a compact positive spectrum, the worst stationary rate equals that on its two endpoints, for every stepsize and every pair of budgets.
\end{theorem}
\begin{proof}
For each mode of a witness with $P>0$ put $x=\sqrt{d/P}$ and $z=n/P$. The largest achievable ratio $Q/P$ with these expenditures is
\[
 (|1-\eta\lambda|+\eta\lambda x)^2+\eta^2\lambda^2 z.
\]
This is convex in $\lambda$ on the positive axis. Move the mode to an endpoint attaining at least its value, choosing a collinear bias of the favorable sign. Since $C=1$, neither budget changes. Modes with $P=0$ can be dropped. Sum the Gram data of coinciding modes and apply Theorem~\ref{th:rate}.
\end{proof}

Consequently an interval of condition numbers costs only two scalar evaluations per price in Corollary~\ref{cor:scalar}. Example~\ref{ex:two} still separates joint testing from two separate scalar rates when the spectrum is the entire interval.

Consider now a prescribed run of $T$ updates with arbitrary continuous coefficients $A_{t,\lambda},B_{t,\lambda},C_{t,\lambda}$ in \eqref{eq:step}. The oracle may observe the full history. At time $t$ allow
\[
 \|D_t\|^2\le \delta_t^2\|Y_t\|^2+\beta_t^2,\qquad
 \E(\|N_t\|^2\mid\text{past})\le\sigma_t^2\|Y_t\|^2+\nu_t^2 .
\]
The additive terms permit a nonvanishing noise floor. Use unit initial norm and let $G_T$ be the supremum of $\E\|X_T\|^2$. Sequential semidefinite estimates for biased stochastic gradient methods were developed in \cite{HSL}. We give a converse for the quadratic model, including a bound on the spectrum size and realization of the entire second-moment trajectory.

\begin{theorem}\label{transient}
Use the per-mode variables $P,M,n,Q,v$ of Theorem~\ref{th:rate} at each time, with the time-dependent coefficients. The value $G_T$ is the maximum of $\sum_\lambda\tr P_{T,\lambda}$ subject to
\[
 \sum_\lambda\tr P_{0,\lambda}=1,\quad
 \sum_\lambda v_{t,\lambda}\le(\beta_t^2,\nu_t^2),
\qquad P_{t+1,\lambda}=Q_{t,\lambda},
\]
\[
 M_{t,\lambda}\succeq0,\quad n_{t,\lambda}\ge0 \qquad(0\le t<T).
\]
At most $2T+1$ eigenvalues and $p+2$ copies per eigenvalue suffice. On a given finite spectrum the problem is a semidefinite program linear in the horizon in its number of fixed-size blocks. Every feasible finite trajectory can be realized with deterministic row Gram matrices throughout, and terminal squared norm equal to its objective almost surely.
\end{theorem}
\begin{proof}
Unconditional expectations of the row Gram matrices and noise energies satisfy the recursion. Conversely prescribe each augmented Gram matrix $M_{t,\lambda}$ using the current state rows realizing $P_{t,\lambda}$. Add an orthogonal noise row of squared length $n_{t,\lambda}$ with a fresh fair sign as in Theorem~\ref{th:rate}. The next Gram matrix equals $Q_{t,\lambda}$ on both branches. The aggregate inequalities therefore hold conditionally.

Normalize one-mode trajectories by
$\tr P_0+\sum_{t<T}(d_t+n_t)=1$, dropping the global budgets. The union over the compact spectrum is compact by the recursion and Gram bounds. Map it to the vector of initial trace, $2T$ expenditures $v_t$, and final trace. All finite aggregates are conic combinations in dimension $2T+2$. Linear dependence permits eliminating generators until at most $2T+2$ remain, by varying coefficients along a dependence until one vanishes. Under the aggregate constraints the total coefficient mass is bounded. Indeed the budgets bound total bias and noise energy at step zero and then by induction at each step, using bounded coefficients and the recursion. This gives compactness of the feasible aggregate set and hence attainment. At an optimum with $2T+2$ positive coefficients there is a dependence after dropping the last coordinate. Small changes along it are feasible in either direction, so they must preserve the objective. Eliminate one more generator.
\end{proof}

\begin{proposition}\label{grid}
Approximate each spectral point by a grid point in the spectrum, with errors in $A,B,C$ bounded in operator norm by $a'_t,b'_t,c'_t$, respectively. Let $a_t,b_t,c_t$ bound their original norms over the spectrum. Starting at $U_0=1,E_0=0$, set $s_t=\delta_t+\sigma_t$, $j_t=\beta_t+\nu_t$ and
\begin{align*}
 U_{t+1}&=(a_t+b_ts_tc_t)U_t+b_tj_t,\\
 E_{t+1}&=(a_t+b_ts_tc_t)E_t+
 (a'_t+b'_ts_tc_t+b_ts_tc'_t)U_t+b'_tj_t.
\end{align*}
Then $\sqrt{G_T}$ exceeds its grid value in root mean square by at most $E_T$.
\end{proposition}
\begin{proof}
Run an optimal realization in parallel with the grid system, retaining separate copies when modes coincide. The original bias and noise rows have prescribed lengths in aggregate. At each step scale each concatenated row down if needed to meet its grid budget, retaining the predictable directions and fair signs. The simulated original history may be kept as internal randomness. Even after conditioning only on the grid history the noise remains centered and its second moment obeys the bound. Since $z\mapsto\sqrt{\delta_t^2z^2+\beta_t^2}$ is $\delta_t$-Lipschitz, the combined change in the two rows is at most $s_t$ times the norm of the difference of measurements. The original state and update error input have norms at most $U_t$ and $s_tc_tU_t+j_t$. If the state difference is at most $E_t$, the measurement difference is at most $c_tE_t+c'_tU_t$. Substitution proves the recursion pathwise. Take root mean squares.
\end{proof}

\section*{The cost of halving the error}
Consider quadratics with Hessian $I\preceq H\preceq\kappa I$ and
minimizer $x_*$. Write $Y_t=H(x_t-x_*)$ and $g_t=Y_t+D_t+N_t$
under \eqref{eq:budgets}. Let $T_*$ be the least $T$ for which
\[
 x_t=x_0+\sum_{j<t}a_{tj}g_j,\qquad
 \E\|x_T-x_*\|^2\le\tfrac12\|x_0-x_*\|^2
\]
holds uniformly in dimension, quadratic, starting point and oracle,
with real coefficients fixed before the run. A fixed planar bias
on a repeated eigenvalue $\lambda$ permits complex multipliers in
$|z-\lambda|\le\delta\lambda$. The two tangents from zero make angles
$\pm\arcsin\delta$ with the real axis. This suggests a corner exponent
from polynomial approximation on spectral sets (compare Azizian
et al., \emph{Accelerating Smooth Games by Manipulating Spectral
Shapes}). In Theorem~\ref{transient} the oracle can also move energy
between modes at every step.

\begin{slateconjecture}
For every fixed $0<\delta<1$ and $0\le\sigma<\infty$,
\[
 \lim_{\kappa\to\infty}\frac{\log T_*(\kappa,\delta,\sigma)}
 {\log\kappa}=\frac{\pi}{2(\pi-\arcsin\delta)} .
\]
Thus the angle would govern acceleration even under predictable
changes of bias and conditional variance of arbitrary fixed size.
\end{slateconjecture}

\begin{slatequestion}
For fixed $0<\delta<1$ and $\sigma=0$, what growth of the memory $m$
is necessary and sufficient to match the halving time $T_*$ up to
a factor $\kappa^{o(1)}$ by stationary recursions
\[
 x_{t+1}=\sum_{j=0}^{m-1}(b_jx_{t-j}+c_jg_{t-j}),\qquad
 \sum_j b_j=1,
\]
with $x_t=x_0$ and $g_t=0$ for negative times?
\end{slatequestion}

\begin{slatequestion}
With the same deterministic bias budget, what is the minimax
halving exponent for all $1$-strongly convex, $\kappa$-smooth
functions when deterministic query points and the final estimate
may be arbitrary functions of the past gradient replies? Here
$Y_t=\nabla f(x_t)$ and the dimension is unrestricted.
\end{slatequestion}

\end{document}